\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,hmargin=1.16in,top=1.02in,bottom=1.06in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks,pdfauthor={Sayed Barez},pdftitle={Finite group actions on complex affine space without a common fixed point}]{hyperref}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\A}{\mathbb A}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\HH}{\operatorname{Hom}}
\newcommand{\aaa}{\mathbb A^1}
\newcommand{\vv}{\mathbf 1}
\newcommand{\D}{\mathcal D}
\newcommand{\LL}{\mathcal L}
\newcommand{\OO}{\mathcal O}
\newcommand{\GW}{\operatorname{GW}}
\title{\vspace{-1.2cm}\bfseries Finite group actions on complex affine space\\ without a common fixed point}
\author{Sayed Barez}
\date{}
\begin{document}
\maketitle
\vspace{-1.5em}
\begin{abstract}
We give a negative answer to Kraft's fixed-point problem for reductive group actions on complex affine space. A finite group admits a faithful polynomial action on some $\mathbb A^n_{\mathbb C}$ with no common fixed point if and only if it is not a Dress group. The action can be chosen so that every proper subgroup fixes a point. More generally, we characterize the subgroup-closed families that occur as exact lists of stabilizers, and for every group outside the Dress family we realize every principal open of affine space as a common fixed locus. The proof realizes an integral permutation-lattice isomorphism by a polynomial map, straightens its graph after adjoining affine coordinates, and eliminates the defining equations of an equivariant incidence variety.
\end{abstract}
\medskip
\noindent{\small\textit{2020 Mathematics Subject Classification.} Primary 14R20. Secondary 14L30, 14F42, 57S17.}

\section*{Introduction}

Kraft asks whether every reductive group acting algebraically on affine space has a fixed point \cite[Introduction and discussion of fixed points]{Kraft}. We work over $\C$ and allow disconnected reductive groups. Finite groups already give a negative answer. In particular there is a faithful polynomial action of $A_5$ on an affine space $X$ for which
\[
            X^{A_5}=\varnothing,\qquad X^H\ne\varnothing
                                  \quad\text{for every } H<A_5 .
\]
The point fixed by a subgroup can depend on the subgroup.

A finite group $G$ is a \emph{Dress group} if it has a series
\[
          P\triangleleft H\triangleleft G,\qquad
          P\text{ a }p\text{-group},\quad H/P\text{ cyclic},\quad
          G/H\text{ a }q\text{-group}
\]
for some primes $p,q$, allowing trivial factors. Replacing $P$ by the largest normal $p$-subgroup of $H$ makes it normal in $G$. Intersecting the series with a subgroup shows that the class is closed under taking subgroups.

\begin{theorem}[Fixed points]\label{thm:A}
For a finite group $G$ the following are equivalent.
\begin{enumerate}
\item $G$ is not a Dress group.
\item $G$ acts by polynomial automorphisms of some $\A^n$ with no common fixed point.
\item There is a faithful such action for which every proper subgroup has a common fixed point.
\end{enumerate}
\end{theorem}

\begin{theorem}[Stabilizers]\label{thm:B}
Let $\mathcal F$ be a family of subgroups of $G$ closed under conjugation and taking subgroups. It occurs as the exact list of point stabilizers of a faithful algebraic action on some $\A^n$ if and only if it contains every Dress subgroup of $G$.
\end{theorem}

\begin{theorem}[Fixed loci]\label{thm:C}
Let $G$ be a finite group outside the Dress family. For every nonzero $p\in\C[t_1,\ldots,t_d]$ there is a faithful polynomial action of $G$ on some $\A^n$ whose entire fixed locus is isomorphic to the principal open $\{p\ne0\}\subset\A^d$.
\end{theorem}

The alternating group $A_5$ has no Dress series because it is nonabelian simple. An abelian group fails to be a Dress group precisely when at least three Sylow subgroups are noncyclic. Indeed, two end factors can absorb the Sylow groups at two primes, and the product of the remaining Sylow groups must be cyclic. Thus $(\Z/30\Z)^2$ also gives an example. The construction uses a finite number of variables, with no assertion about the minimum dimension. The problem for connected semisimple groups remains separate.

\paragraph{Prior work.}
Oliver's classification concerns finite contractible complexes \cite{Oliver}. The fixed-point obstruction in the Dress case holds for integrally acyclic complex affine varieties by the Petrie--Randall congruence recorded in \cite[p.~1250]{F}. Dovermann, Masuda and Petrie \cite{DMP} constructed real algebraic actions on varieties diffeomorphic to Euclidean space. Our earlier paper \cite{Barez} realized the finite-group criterion on smooth contractible affine complete intersections. Its proof did not give polynomial coordinates on those varieties.

\paragraph{The passage to affine space.}
Sections~1--4 recall and modify the construction of \cite[\S\S1--4]{Barez}. We put high powers on the coefficients at the roots. This keeps the equation of the source linear in the projection variables $x$ and makes the following comparison possible. After adjoining affine factors both models have the form
\[
          \D_r(P)=\{(x,y,z)\mid x\cdot y=P(z)\}
\]
times affine space. The map between the models need only be equivariant at the start. We identify the underlying variety by changes of coordinates that need not respect the group action.

In Sections~5 and~6 we realize the required integral cohomology map by a stabilized isomorphism. Sections~7 and~8 connect the original map to this isomorphism by polynomial homotopies, comparing the preimages of the roots one at a time on two-dimensional slices of the $x$-space. Section~9 turns these homotopies into an automorphism of an ambient product. Section~10 uses the resulting graph coordinates to reduce the incidence equations to
\[
                              u=M'h(p)
\]
with $h$ independent of $u$. We can then eliminate $u$. The auxiliary variables are included in the equivariant construction before this elimination, so the argument does not require cancellation of affine factors. Sections~11 and~12 prove Theorems~\ref{thm:B} and~\ref{thm:C}.

\section{From a complex to two permutation lattices}
For a Dress group, the Petrie--Randall fixed point congruence \cite[p.~1250]{F} on a mod-$p$ acyclic variety gives $\chi(X^G)\equiv1\bmod q$. Integral acyclicity suffices by universal coefficients, so this proves necessity in Theorem~\ref{thm:A}. Equivalently one can use Smith theory on $P$, the finite-order Lefschetz formula on $X^P$ for a generator of $H/P$, and then the Euler characteristic congruence for the $q$-group. Applied to each Dress subgroup this also proves necessity in Theorem~\ref{thm:B}, since the family is downward closed.

Fix a group outside this class. For a finite $G$-set $S$ write $\Z[S]$ for the lattice on its points and $\vv_S$ for their sum. 
\begin{lemma}\label{lem:lattices}
There are finite $G$-sets $A_0,B_0$ with
\begin{equation}
         A_0^G=\varnothing,\qquad B_0^G=\{*\},\qquad
                         \Z[A_0]\simeq\Z[B_0].
\end{equation}
\end{lemma}
\begin{proof}
By Oliver's theorem \cite{Oliver,KW} there is a finite contractible $G$-complex without a fixed point. Use cellular chains of a $G$-CW complex, with each cell fixed pointwise by its stabilizer. Its augmented integral chains split equivariantly by \cite[Theorem~1.4 and Section~7]{KW}. We recall the argument to emphasize the integral assertion.

For a prime $p$ take a Sylow subgroup $P$. Every $J\le P$ has a mod-$p$ acyclic fixed subcomplex by Smith theory. Its augmented chains are thus exact over $\Z_{(p)}$ by finite generation and universal coefficients. Construct a $P$-equivariant chain contraction $s$ over this ring, taking each cell into chains on the fixed subcomplex of its stabilizer. Start with a $P$-fixed vertex for the augmentation. Inductively on an orbit representative $\sigma$ fill the cycle $\sigma-s\partial\sigma$ in the fixed subcomplex of its $P$-stabilizer. Each cell in the boundary has at least that stabilizer, so the cycle lies there. Extend by translation. Averaging the translates $\tau s\tau^{-1}$ over $\tau\in G/P$ gives a $G$-equivariant contraction over $\Z_{(p)}$ since $[G:P]$ is a unit there. Integral solvability follows because the equations for an equivariant contraction form a finite linear system over $\Z$ and its cokernel detects a nonzero obstruction at some prime if one exists. Splitting each term into boundaries and preceding boundaries identifies the direct sums in the two parities. Orient cells consistently on each orbit. The even cells give $A_0$, the odd ones plus the augmentation in degree $-1$ give $B_0$. This proves (1).
\end{proof}

We may enlarge both sets by the same $G$-set with no global fixed point, denoted by $F$. Require $F$ to contain $G/J$ for every proper subgroup $J$ and several free orbits. In particular $\Z[F]$ splits as $\Z\vv_F\oplus T$ because the sizes of the coset sets for the Sylow subgroups have gcd one, giving an invariant integral functional with value one on $\vv_F$. Each Sylow subgroup is proper. Let $A=A_0\sqcup F$, $B=B_0\sqcup F$, $I=B\setminus\{*\}$. Then
\begin{equation}
             \Z[I]\simeq\Z[B]/\Z\vv_B\simeq\Z[A]/\Z\vv_A .
\end{equation}
The first identification uses the omitted fixed point. For the second, removing the full constant vector on either side removes precisely the split copy of $\Z$ in $\Z[F]$, by projection along that vector. Indeed, in $\Z[A_0]\oplus T\oplus\Z\vv_F$ the map $(a,t,n\vv_F)\mapsto(a-n\vv_{A_0},t)$ has kernel $\Z\vv_A$. Use the same formula for $B$ and apply (1).

\section{Smooth models for the lattices}
We first choose the enlargement $F$ concretely so that $B$ is the set of simple zeros of an equivariant polynomial $h_B:W\to W$ with $W^G=0$ and $\dim W\ge3$.

For each orbit $O$ in $B_0-\{*\}$ and in the required list of extra orbits use a separate copy of the sum-zero representation $W_O\subset\C[O]$. For $d=|O|\ge3$ take
\[
       (h_O(z))_i=z_i^2-z_i-\frac1d\sum_{j\in O}(z_j^2-z_j).
\]
The roots are the origin and two-value tuples. The two values add to one and the zero-sum condition determines them from their multiplicities, which cannot be equal. The roots are simple. At a nonzero root, each vector in the kernel of the differential becomes constant after multiplying its entries by the respective $2z_i-1$. These two nonzero factors are opposite, and the multiplicities are unequal. Thus the vector was zero. At zero the differential is minus the identity. Choosing the exceptional value in a single slot gives a copy of $O$ among the roots. For $d=2$ use $z^3-z$ on the sign line, with two nonzero roots exchanged.

Take the direct sum $W$ of these representations and the product map. Its only fixed root is the origin. Roots supported on one summand supply all specified orbits, disjointly. All surplus points are absorbed into $F$ and the same $F$ is added to $A_0$. This realizes exactly the situation of (2).

On $V=\C[A]\oplus\C$ use coordinates $v=((v_a)_{a\in A},\lambda)$ and the equivariant map
\[
  h_A(v)=\left((v_a^2-v_a)_{a\in A},
     \ \sum_a v_a-1+\lambda\sum_a v_a\prod_{a'\ne a}(1-v_{a'})\right).
\]
Its roots are the individual basis vectors with $\lambda=0$, and all are simple. Indeed if the number of entries equal to one differs from one, the last equation cannot hold. With one such entry the coefficient of $\lambda$ is one.

\paragraph{A common construction.} Given either map $h:U\to U$ and an $r$-dimensional representation $R$ to be specified, put
\[
 S(h,R)=\{(v,x,K)\in U\times R\times\HH(R,U)\mid h(v)=Kx\}.
\]
Write $E_a$ for $x=0,v=a$ at a root of $h$. The variety is a smooth affine complete intersection. At $x\ne0$ vary $K$ and at $x=0$ vary $v$ for surjectivity of the differential. Above $x\ne0$ one has a Zariski locally trivial affine bundle over $U\times(R-\{0\})$. The $E_a$ are disjoint affine spaces of codimension $r$, with normal coordinates $x$. The open part is dense and irreducible.

\begin{lemma}\label{lem:coh}
The only possibly nonzero positive-degree integral cohomology is
\begin{equation}
            H^{2r}(S,\Z)=
            \bigoplus_{h(a)=0}\Z[E_a]\bigg/\Z\sum_a[E_a].
\end{equation}
\end{lemma}
\begin{proof}
The boundary from degree $2r-1$ of the complement to the Thom groups of the closed pieces is the diagonal map $\Z\to\bigoplus_a\Z$, by naturality under projection to $R$, which is transverse to zero. All orientations are complex. The long exact sequence of the pair gives (3).
\end{proof}

\section{Realizing every equivariant integral matrix}
We will construct an equivariant polynomial morphism
\[
         f:S_A=S(h_A,R)\ \longrightarrow\ D=S(h_B,R)
\]
realizing (2) by pullback under (3). In fact the following method realizes \emph{any} $G$-linear map from $\Z[I]$ to $\Z[A]/\Z\vv_A$. It is important that $R^G=0$. The construction needs no nontrivial character of $G$. We use the basis of $\Z[B]/\Z\vv_B$ indexed by $I=B-\{*\}$.

For each $b\in I$ write the desired image of the basis element as $-\sum_a k_{ab}[E_a]$, with $k_{ab}$ strictly positive integers. A common constant can be added in each column. Use an invariant array, $k_{ga,gb}=k_{ab}$. Indeed a representative of a column is already invariant under the stabilizer of that column, since its difference with a translate is constant and has sum zero. Choose $N>\max k_{ab}$ and set
\[
                           P_b(v,t)=\sum_{a\in A}v_a^N\,t^{k_{ab}} .
\]

\paragraph{Parabolas and first derivatives.} In the complex permutation module on $I$ let $U_0$ be the direct sum of the sum-zero subspaces of its orbits. Take $R=U_0\oplus U_0\oplus R_1$ where $R_1^G=0$ and $\dim R_1\ge |I|+2$, using copies of the augmentation representation of the regular action. Subtract the orbit average from each standard basis vector to get a vector $e_b$ in $U_0$. These are nonzero and pairwise distinct. Set
\[
    d_b=(e_b,0,0),\qquad \gamma_b(t)=(t e_b,t^2e_b,0).
\]
Choose linear functions $\ell_b$ on the first summand dual to $e_b$ in the sense $\ell_b(e_b)=1$ and translate them equivariantly, using averaging over the stabilizer. Extend them by zero on the remaining summands. Then
\[
           t_b=\ell_b(x),\qquad \xi_b=x-\gamma_b(t_b)\in\ker\ell_b
\]
are polynomial coordinates on $R$, with inverse $(t,\xi)\mapsto\gamma_b(t)+\xi$. Distinct parabolas meet only at zero. Equality of their two nonzero first components and their two second components forces equality of the parameters, then of the vectors. This remains true for an orbit of size two, where a construction with lines would identify the two directions.

Let $J_b$ be the ideal of the parabola in $\C[R]$, generated by the components of $\xi_b$. For a single sufficiently large $M\ge1$ there is an equivariant polynomial $w:V\times R\to R$ satisfying
\begin{equation}
 w(v,x)\equiv t_b^M\big(d_bP_b(v,t_b)+\xi_b\big)
                         \pmod {J_b^2}\qquad(b\in I).
\end{equation}
For each $b$ the zero set of $J_b^2+\bigcap_{c\ne b}J_c^2$ is contained in the origin, so a power of $t_b$ belongs to this sum by the Nullstellensatz. Take a common exponent and choose $u_b\in\bigcap_{c\ne b}J_c^2$ congruent to $t_b^M$ modulo $J_b^2$. Multiply each parenthesis in (4) by $u_b$ and sum. Averaging the resulting polynomial over $G$ preserves the prescriptions since the entire list is equivariant. In particular $w(v,0)=0$.

\paragraph{Isolating the prescribed pieces.} Regard $w$ as a map on $S_A$. In its zero scheme distinguish
\[
                Z_b=\{t_b\ne0,\ \xi_b=0,\ P_b(v,t_b)=0\}.
\]
These pieces are closed in $S_A$. Any limit at $t_b=0$ on the parabola must have $x=0$, hence $v=a$ a root. On the inverse image of the parabola, locally there,
\[
        v-a\in(t_b),\qquad P_b(v,t_b)=t_b^{k_{ab}}\cdot\text{unit}.
\]
In fact $h_A(v)=K\gamma_b(t_b)$ and the components of $h_A$ generate the maximal ideal of $a$ locally in $V$. The $a$-coordinate of $v$ is a unit reducing to one. Every other coordinate contributes a term divisible by $t_b^N$ because we raised its coefficient to the $N$th power. This proves the assertion. Thus the open zero locus cannot accumulate there. The argument applies at every finite value of $K$.

Each $Z_b$ is also open in the zero scheme of $w$, including scheme structure. In the decomposition $R=\ker\ell_b\oplus\C d_b$, the first block of $w$ is $(t_b^M I+O(\xi_b))\xi_b$ and the second is $t_b^M P_b+O(\xi_b^2)$. On an open neighborhood of $Z_b$ the first matrix is invertible and $t_b$ is a unit, so the equations are related to $(\xi_b,P_b)$ by an invertible matrix. This also shows that no restriction on the residual zeros of $w$ is needed. All other zeros form one open-and-closed part and can be assigned the same label.

Prescribe $z=b$ on the piece $Z_b$ and $z=*$ on that remaining part, with these roots regarded as points of $W$. This gives an equivariant map of the zero scheme to $W$. Lift it to a polynomial map on $S_A$ and average over $G$. The components of $h_B(z)$ then belong to the ideal of the components of $w$. Writing $h_B(z)=Yw$ and averaging the coefficient matrix gives an equivariant $Y$. Thus
\[
                          f=(z,w,Y):S_A\to D
\]
is a regular equivariant map.

\section{The integral calculation}
Denote by $T_b$ the piece $w=0,z=b$ of $D$.
\begin{proposition}\label{prop:pullback}
For $b\in I$ one has $f^*[T_b]=-\sum_a k_{ab}[E_a]$. In particular the choice (2) makes $f$ an integral cohomology equivalence.
\end{proposition}
\begin{proof} Use the complex Thom class of zero in $\C^r$. Pullback by a map to $\C^r$ gives a class with support on the zero set and zero ordinary image in positive degree. On disjoint closed pieces it splits by excision. An invertible change of the tuple by a matrix of regular functions on a neighborhood preserves this supported class, since it is a pullback of the oriented Thom class of the trivial vector bundle. Explicitly, for a tuple $u$ on $S_A$ the supported class is the image of the generator of $H^{2r}(\C^r,\C^r-\{0\};\Z)$ in $H^{2r}(S_A,S_A-u^{-1}(0);\Z)$. This applies to singular zero sets as well.

On $S_A$ use the auxiliary tuple $(\xi_b,P_b(v,t_b))$. Its zero set consists of $Z_b$ together with all $E_a$, disjointly. Its coefficient on the Thom class of $E_a$ is $k_{ab}$. Indeed in a transverse complex disk at a point of $E_a$ hold $K$ constant. Then $x$ gives local coordinates, since the root $a$ is simple. After setting $\xi_b=0$, the remaining equation is $t_b^{k_{ab}}$ times a unit. Its local degree is the positive integer $k_{ab}$.

The ordinary image of the contribution on $Z_b$ is therefore
\[
                             -\sum_a k_{ab}[E_a].
\]
On that piece (4) computes the same supported class using $w$. Since $w$ gives normal coordinates for $T_b$, the piece in question is exactly the pullback contribution for $[T_b]$ and there are no others. This proves the claimed realization. Equation (3) gives the last assertion.
\end{proof}

\section{Changing the equations after adding variables}
From now until Section 10 the geometry is nonequivariant. A stable isomorphism means an isomorphism after taking products with affine spaces, possibly of different dimensions.

\begin{lemma}[Changing generators]\label{lem:change}
In a polynomial ring $R_0$ let $u,k$ be columns of length $m$ and $h$ another column, possibly empty. Suppose
\[
 I=(u,h)=(k,h),\qquad k=Bu+Ch,
\]
where $\bar B$ modulo $I$ is invertible and lifts stably. The latter means that $\operatorname{diag}(\bar B,1_s)$ lifts to an invertible matrix over $R_0$ for some $s$, with $1_s$ the identity. For a sufficiently long column $v$ of independent variables there is an invertible polynomial matrix $T$ with
\begin{equation}
               T\binom{u}{v}=\binom{k}{v}\pmod{(h)}.
\end{equation}

\end{lemma}
\begin{proof}
Introduce variables $v_{ij},z_{ib}$, with $j$ ranging over $u$ and $b$ over $h$. Use the following first $m$ rows of a matrix on the column of $u$ and all new variables, with coefficients in the enlarged ring. Row $i$ evaluates to
\[
  \sum_j (B_{ij}-v_{ij}u_j)u_j+\sum_j u_j^2v_{ij}+\sum_b h_b^2 z_{ib}.
\]
This equals $k_i$ modulo $(h)$. The rows have full rank everywhere by a diagonal minor if some $u_j$ or $h_b$ is nonzero, and by $\bar B$ otherwise. The matrix splits by the unit ideal of maximal minors and its kernel is stably free. Append zero columns with new variables to make this kernel free. Complete the matrix to an invertible $T_0$. Denote all new variables by $v$.

Modulo $I$, $T_0$ is block lower triangular with diagonal blocks $\bar B$ and $A(v)$. Hence $A(v)^{-1}$ lifts stably. Indeed the lower off-diagonal block can be cleared by a unipotent matrix which lifts. Cancel the first diagonal block after adding identity blocks, using the assumed lift, then permute blocks and invert. Append the necessary identity rows and variables and apply the lift to the lower outputs. They are now $v$ modulo $I$. Subtract multiples of the first outputs to obtain $v$ modulo $(h)$, since $I=(k,h)$. This proves (5).
\end{proof}

\begin{lemma}[Transport of complete intersections]\label{lem:center}
Suppose two smooth affine complete intersections with full-rank defining columns $h_1,h_2$ are stably isomorphic by a specified map on their products with affine space. For a column $F$ of length $d$ on a common base, the varieties
\[
                       h_i(p_i)=K_iF
\]
with free matrices $K_i$ before imposing the equations are stably isomorphic over that base. Over $F=0$ the isomorphism projects to the specified map, keeping track of the original affine factors.

\end{lemma}
\begin{proof}
Adding a free variable to the center adds one to this model. Adding an ambient coordinate and its vanishing to the center adds a free row of $K_i$, by elimination. Thus one may start with isomorphic centers embedded in affine spaces with equal ambient and equal normal dimensions. Adjoin a spare copy of the opposite ambient space to each, constrained to be zero on the center. For polynomial extensions $a,b$ of the given isomorphism and its inverse, the two shears with swap
\[
                      (p,q)\longmapsto(q+a(p),p-b(q+a(p)))
\]
carry one enlarged center to the other, inducing the specified map.

In the resulting common ambient space the transported and standard columns $H,h$ generate the same ideal, so $H=Ch$ with $C$ invertible on the center by the conormal frames. The following step removes any lifting issue. Adjoin free coordinates $\lambda$ and additional vanishing coordinates $\tau$, both of length that of $h$. Express the old pair $(\lambda,\tau)$ in terms of the new pair by an invertible matrix reducing modulo $(h)$ to $\operatorname{diag}(C,C^{-1})$. Such a lift exists over any quotient ring. In fact the product of upper, lower, upper unitriangular blocks with entries $C,-C^{-1},C$ is block antidiagonal with entries $C,-C^{-1}$. Multiply by the inverse of the corresponding constant matrix at $C=1$ and lift the individual factors.

Now $(H,\tau_{\rm old})$ and $(h,\tau)$ generate the same ideal. Modulo this ideal the transition matrix is lower triangular in blocks with diagonal $C,C^{-1}$. It therefore lifts invertibly. Apply (5) with empty error column to these two columns, adding more vanishing coordinates. They are now related by an invertible polynomial matrix. The corresponding change of rows of $K_i$ gives the asserted isomorphism. For example, when the enlarged columns satisfy $H=T h$, the matrix variable changes from $K$ to $T K$ over the base. The inverse uses $T^{-1}$. All the changes after the shears preserve the previous ambient coordinates on the centers.
\end{proof}

\paragraph{Standard models.} In particular, for a set of simple roots, choose distinct complex numbers $c_a$ labelling them and set $P(z)=\prod_a(z-c_a)$. Taking $F=x$ gives a stable identification of $S(h,R)$ with
\begin{equation}
       \D_r(P)=\left\{(x,y,z):\ \sum_{i=1}^r x_i y_i=P(z)\right\}
\end{equation}
preserving $x$ and the labels over zero. Equation (3) applies to these models. We write $E_a$ for the corresponding affine strata also in (6).

\section{The full integral linear group on the root classes}
\begin{proposition}\label{prop:gl}
Suppose $P$ in (6) has $m+1$ distinct roots. Every element of $\GL_m(\Z)$ on the quotient (3) is induced by an automorphism of some $\D_r(P)\times\A^l$. Moreover the automorphism can preserve $x_2,\ldots,x_r$ exactly. \end{proposition}
The point is to obtain elementary additions to a basis of root classes. Permutations of all the roots in a single fiber would give only a finite subgroup.

\paragraph{The surface.} Start with a plane with coordinates $(x,w)$. For $i=1,\ldots,m$ choose $a_i\in\C$ and $c_i\in\C^\times$, with the $c_i$ distinct even if all $a_i$ coincide. Attach a plane with coordinates $(s_i,w_i)$ for each $i$, along $s_i\ne0$ by
\begin{equation}
              x=a_i+s_i,\qquad w=w_i+c_i/s_i .
\end{equation}
Outside the first plane these charts add disjoint lines $L_i$ given by $s_i=0$. Distinct added charts intersect only in the first plane. At a value $a$ among the $a_i$ the original plane gives one further line $L_{a,0}$ over $a$.

The result is smooth affine. To see this let $q(x)$ be the product of $x-a$ over the distinct values and put $z=q(x)w$. Choose a polynomial $P_0(x,z)$ with
\[
             P_0(a,z)=z\prod_{a_i=a}(z-q'(a)c_i)
\]
at each value, by interpolation. The equation $q(x)y=P_0(x,z)$ gives the surface. On the first chart substitute $z=q w$ and on the $i$th chart substitute $z=q w_i+c_i q/(x-a_i)$. In each case the numerator is divisible by $q$, since at every special value the chosen $z$ specializes to a root. At the center $x=a_i$ of that chart one keeps the chosen root, and at other special values one keeps the original root zero. For the inverse, on the open retaining exactly these lines in the special fibers, the difference of $z$ and the chosen polynomial section of the $z$-line is divisible by $q$. This holds because each retained fiber there is reduced. The quotient yields the chart coordinate. These inverse charts cover since every root belongs to a chart.

When all $a_i=0$, this is $\D_1(P)$ with roots $0,c_1,\ldots,c_m$. Translation of $z$ allows us to start there for any $P$, using one designated root as zero. The classes of the $L_i$ form a basis of $H^2$. We next show that the lines $L_i$ can be kept individually while the values $a_i$ are redistributed arbitrarily, after stabilization.

\paragraph{Moving the special values independently.} Fix distinct constants $b_i$. Above the original plane add one coordinate $\lambda$. On chart $i$ add $t_i$ with
\[
                         \lambda=b_i+s_i t_i .
\]
This gives an affine-line bundle. Replace $a_i$ by any $a'_i$, retaining the $c_i,b_i$. Choose a polynomial $B$ such that $B(\lambda)\equiv a'_i-a_i\bmod(\lambda-b_i)^3$ for every $i$. On the original plane with its new coordinate set
\[
                  x'=x+B(\lambda),\qquad w'=w,\qquad\lambda'=\lambda .
\]
This is an isomorphism of the two total spaces. In fact on the $i$th chart,
\[
 s'_i=s_i+s_i^3 M_i,\qquad
 w'_i=w_i+c_i(1/s_i-1/s'_i),\qquad
 t'_i=t_i s_i/s'_i
\]
with $M_i$ polynomial in the chart coordinates. These formulas are regular where $1+s_i^2 M_i$ is a unit, a neighborhood of the whole added line and its fibers. The same applies to the inverse using $-B$. They send the inverse image of each $L_i$ to the inverse image of $L'_i$.

Write $D_L=\sum_i L_i$. The translation line bundle of the affine-line bundle is $\LL=\OO(-D_L)$, as its fiber coordinates obey $\delta\lambda=s_i\delta t_i$. The bundle has a section by affineness of the surface, so its total space is that of $\LL$. Furthermore $\LL\oplus\LL^{-1}$ is trivial. Indeed the ideal of $D_L$ is generated by $q(x)$ and a function equal to zero on all the added lines and one on all the original special lines. Such a function exists by the Chinese remainder theorem and $q$ cuts each fiber simply. The resulting surjection $\OO^2\to\LL$ splits, and its kernel is $\LL^{-1}$ by determinants. If $\phi$ is the isomorphism just constructed and $\pi,\pi'$ are the bundle projections, then $\phi^*(\pi')^*D_{L'}=\pi^*D_L$. Indeed the chart formula gives $s'_i/s_i=1$ along $s_i=0$. Thus the pulled-back inverse line bundles correspond. Taking their total spaces gives an isomorphism of the two surfaces times $\A^2$, preserving the specified boundary classes.

\paragraph{Changing the retained lines.} At each special value we can also permute all the lines over that value after stabilization. Indeed form a base from the $x$-line by giving it one origin over each special value for each line in that fiber. More explicitly, take one copy of the line for each choice of a retained line at every special value. Glue by identity where the choices agree, deleting the values of disagreement from an overlap. The surface is a torsor for the additive group over this base. We use Danielewski's fiber product argument, as in \cite[\S2.2]{MP}. Above a chart with choices indexed by $J$ the coordinate is $w-\sum_{i\in J}c_i/(x-a_i)$, omitting original choices in this sum. The transition functions are translations by (7). For any permutation of the origins over their respective values, form the fiber product of two copies of the surface over this base, twisting one of their maps by the permutation. Each projection is a translation torsor over an affine surface, hence trivial. Its two product descriptions give the stable map with prescribed permutation.

At any one special value, the sum of all the fiber classes is zero since it is the divisor of $x-a$. Put $i$ alone over a value, swap it with the original line there, and return by the preceding isomorphism. This negates the $i$th basis vector and fixes all others. Put $i,j$ alone together over a value and swap $i$ with the original line there. This replaces the $i$th vector by the negative of the sum of the $i$th and $j$th, fixing the others. Composing gives the elementary additions. Together with permutations these generate $\GL_m(\Z)$ by integral row reduction. Compositions use common stabilizations.

\paragraph{Raising the rank.} Apply the transport in Section 5 with center $\D_1(P)$ and $F=(x_2,\ldots,x_r)^t$. The new model is (6) up to changing signs of matrix entries. The resulting stable map preserves $F$ and restricts over $F=0$ to a map covering the given stabilized surface automorphism. The inclusion of this zero locus is regular with the displayed normal coordinates. Its Gysin map takes each surface class to its namesake in (3), by composition of the transverse inclusions. Naturality gives the prescribed matrix at rank $r$. Arbitrary relabellings between two different polynomials with the same number of roots are also available by the last paragraph of Section 5. This proves Proposition~\ref{prop:gl}.\hfill\qedsymbol

\section{Polynomial homotopies with several labels}
A polynomial homotopy on an affine variety $T$ is a morphism on $T\times\A^1$ with the given endpoints at zero and one. We allow finite chains, reversing the parameter if necessary. Use coordinates $(w,y,z)$ in a target $\D_r(P)$, and single out a root $c_*$. The other roots are called labels.

\paragraph{Recording the preimages.} For a map from $T$ to the target, $w=0$ splits scheme-theoretically according to the value of $z$ at a root, since $P$ is squarefree. For each label $b$ record its ideal $J_b$ and the $r$ entries of $w$ modulo $J_b^2$. This ordered list generates $J_b/J_b^2$. We call it a frame here, even when the generators need not be independent. All ideals of different labels are comaximal. The empty piece uses the unit ideal. We record nothing for $*$.

Conversely any such data give a map. Choose $w$ lifting the lists by the Chinese remainder theorem. Each specified piece is open and closed inside $w=0$, with its full scheme structure. Indeed $J_b=(w)+J_b^2$ implies $J_b=(w)$ locally along that piece by Nakayama's lemma. The remaining clopen piece receives the value $c_*$. Lift these values of $z$ from the zero scheme to $T$. Now $P(z)$ is in $(w)$, giving $y$ with $w\cdot y=P(z)$.

\begin{lemma}[Lifting labelled data]\label{lem:labels}
A polynomial family of such data gives a chain of homotopies between any maps realizing the endpoint data.
\end{lemma}
\begin{proof}
Work over $\C[T][t]$ where $t$ is the homotopy parameter. Choose $w$ first over the polynomial ring. To prescribe both endpoints, correct it by elements of $\prod_b J_b^2$. This ideal specializes onto the product of the squared endpoint ideals, which is also their intersection. Lift each endpoint correction and multiply by $1-t$ or $t$, respectively. Choose $z,y$ as above. For a fixed $w$ and the same labelled pieces any two choices of $z$ differ by $w\cdot\delta$. Interpolate $z'=z+t w\cdot\delta$ and change $y$ to $y+tP[z,z']\delta$, where $P[a,b]=(P(b)-P(a))/(b-a)$ is a polynomial. The remaining choices of $y$ are joined by linear interpolation. These paths correct the choices separately at the two ends.
\end{proof}

In particular, on one piece any elementary row change of its frame over the coordinate ring of the piece is allowed, by scaling the elementary parameter along a line. This also permits any constant determinant-one change. For a unit $u$, the matrix $\operatorname{diag}(u,u^{-1})$ on two entries is elementary by the block calculation of Section 5. These changes can be made independently for different labels.

\paragraph{One label on a slice.} Let
\[
               T=\D_r(P_A)\times\A^a,\qquad r\ge3.
\]
The projection of $T$ to the first $r$ coordinates is denoted by $x$. For a two-plane $M\subset\C^r$ through zero, let $T_M$ be the inverse image of $M$. In linear coordinates putting $M$ first, with inverse transpose applied to $y$, it is $\D_2(P_A)$ times affine space. The other $r-2$ coordinates $x_\perp$ are transverse equations. Indeed on the slice the differential of the defining equation in the two pairs and $z$ never vanishes.

The Gysin map
\begin{equation}
                     H^4(T_M,\Z)\longrightarrow H^{2r}(T,\Z)
\end{equation}
is an isomorphism by (3), taking the classes at the roots to the corresponding classes. Suppose one label is specified by an ideal containing $x_\perp$ with frame of the form $(a_1,a_2,x_\perp)$, up to the changes just allowed. On the slice its first two entries give data for the single nonpreferred label of
\[
              Q_4=\{w_1 y_1+w_2 y_2=z(z-1)\}.
\]
Choose the root $1$ for that label. The class of the original label in $H^{2r}(T,\Z)$ is the image under (8) of the pullback of the generator at $1$. In fact Thom pullback with support for the concatenated tuple first uses the transverse normal coordinates of the slice, then the two entries on it. Changing a lift by an element of the square of the ideal preserves the ordinary class by the homotopy construction. This also follows by local invertible changes of generators near the piece, so no smoothness of the piece is assumed.

\begin{lemma}[Comparison on a slice]\label{lem:slice}
Two maps $T_M\to Q_4$ giving the same pullback of this generator are polynomially homotopic by a finite chain.
\end{lemma}
\begin{proof} Use the unstable $\aaa$-homotopy category for the Nisnevich topology over $\C$. For $\D_2(P_A)$ the open retaining just one piece over $x=0$ and the whole of $x\ne0$ is $\aaa$-contractible. To see this let $a_0$ be its retained root and write $P_A(z)=(z-a_0)P_1(z)$. From affine space with coordinates $x,L\in\C^2$ and $j\in\C$ map to the open by
\[
       z=a_0+L\cdot x,\qquad y=P_1(z)L+j(-x_2,x_1).
\]
For fixed $x,y,z$ in the open these are consistent linear equations in $L,j$ of rank two. For $x\ne0$ first choose $L\cdot x$, then the remaining difference is a multiple of $(-x_2,x_1)$. At $x=0$ use $P_1(a_0)\ne0$. Constant rank gives a locally trivial affine bundle, hence an $\aaa$-equivalence by descent.

Collapse this open to a basepoint. Homotopy purity \cite[Section~3, Theorem~2.23]{MV} (see also \cite[Theorem~2.10]{WW}) identifies the cofiber with a wedge of one $(\mathbb P^1)^{\wedge2}$ per omitted root, using the normal coordinates $x$ over affine pieces. The same argument gives a single sphere for $Q_4$. Affine factors do not affect the calculation. Pointed maps from the wedge to that sphere are given by one motivic degree per summand, by Morel \cite[Corollary~3.7]{Morel}. Each degree group is $\GW(\C)=\Z$. Complex realization identifies it with the ordinary degree, since realization preserves the suspension sum and sends the identity to degree one. For clarity one can point the two maps before comparing. Fix a source point on a retained piece and a target point on its retained piece. Each map may be moved to have the required value there by constant automorphisms of $Q_4$ joined to the identity by polynomial homotopies. Indeed the elementary moves of Section 9 carry any point to the same constant $o$, using only shears, skew shifts and determinant-one matrices on the two $x$ entries. Over $\C$ these matrices are products of elementary matrices. Apply the pointed computation to the adjusted maps and then forget the points. Finally the source is smooth affine, so Asok \cite[Theorem~2 and Corollary~3.1.1]{Asok} identifies free motivic classes into $Q_4$ with polynomial homotopy classes. Our sign convention for $Q_4$ differs from the convention with $z(1-z)$ by negating $y$. This is the only target where we use that representability result.
\end{proof}

A family of the single-label data on $T_M$ extends back to $T$ by taking the inverse image ideal under restriction to $T_M$, lifting the two frame entries, and appending $x_\perp$. The entries generate modulo the square since they do on the slice and the transverse equations have been included. Different lifts differ by multiples of $x_\perp$, removable by elementary changes. The ideal construction commutes with evaluating the homotopy parameter, as the kernel of restriction is generated by those fixed transverse coordinates. Therefore one may compare a single label in $T$ whenever its two frames have the above form, its two classes agree, and the other labels miss the entire slice. The other labels can be kept unchanged throughout.

\section{Comparing the equivariant map with an isomorphism}
\begin{proposition}\label{prop:chain}
After adding sufficiently many affine factors to make the source and target dimensions equal, the map $f$ from Section 3, ignoring the new source coordinates and with zero new outputs, is connected to an isomorphism by a finite chain of polynomial homotopies.
\end{proposition}

Use Section 5 on both sides, preserving the coordinates $x$ and $w$ respectively. The two root counts are equal by (1). The source and target can be identified with $T=\D_r(P_A)\times\A^a$ and $\D_r(P_B)\times\A^a$. By Section 6 there is an isomorphism $g$ of these products with $g^*=f^*$ on (3), preserving coordinates $2,\ldots,r$ of the two projections. We may take $a$ as large as needed by adding more factors. In the comparison, any extra target affine coordinates may be varied by linear homotopy. Stable changes of the source preserve each prescribed locus in $x$ by construction. The changes of the target preserve $w$ and the labels over $w=0$, scheme-theoretically by the root decomposition.

\paragraph{Separating the labels for $g$.} Choose the first axis of $x$ in the first $U_0$ of Section 3. Precompose $g$ with the homotopy that multiplies the auxiliary affine coordinates of the source by $1-t$, ending with these coordinates zero. Also contract the $y$ coordinates on every $E_a$ to zero by a polynomial homotopy of the source. Explicitly, choose $b(z)$ with $b(c_a)P_A'(c_a)=1$ at each root. Put
\[
       \delta=-t b(z)y,\qquad z'=z+x\cdot\delta,\qquad
                      y'=y+P_A[z,z']\delta .
\]
This fixes $x$ and at $x=0$ replaces $y$ by $(1-t)y$. The image over $x=0$ at the endpoint is now a finite set. Postcompose $g$ on this finite set and everywhere else by the shear
\[
 z'=z+t y_1,\qquad w'_1=w_1+tP_B[z,z']
\]
of the target, keeping the remaining coordinates. A single constant $t$ makes $w'_1$ nonzero on the finite image. If $w_1=0$ there, then all $w_i=0$ and $P_B'(z)\ne0$, so the linear coefficient in $t$ is nonzero. This shear is joined to the identity.

The label pieces of the new map are pairwise disjoint, lie on the inverse image of the first axis, and avoid $x=0$. Their frames are $(w'_1,x_2,\ldots,x_r)$, writing $w'_1$ also for the composite function. Choose an independent coordinate vector $l_b$ in the spare summand $R_1$ for each $b\in I$. Move each piece to the $l_b$-axis by a separate family of rotations of the $x$-space in the plane of the first axis and $l_b$. Use a determinant-one matrix interchanging the axes up to sign and its factorization by elementary matrices. Use the inverse transpose on the $y$-space of $T$. Transport the ideal and the frame by the automorphism. At all stages the moving piece misses zero in $x$, and every already moved piece is on a different spare axis. During the movement of the first part of a rotation the line could still be the original line. To avoid a collision with pieces still there, first shear the first axis toward $l_b$ by adding $t x_1$ to its $l_b$ coordinate. For $t\ne0$ the lines are distinct, and at zero the original pieces were disjoint. Then subtract the $l_b$ coordinate from the first through a shear, keeping the new coordinate nonzero on that piece. The two shears suffice since only the image of the first axis is prescribed. These are disjoint families over the whole parameter line, since intersection of two closed pieces would give a common closed point in some fiber. Section 7 turns these families of data into polynomial homotopies.

\paragraph{Separating the labels for $f$.} For each $b$ start with the piece $Z_b$ of Section 3. Transport it independently by adding $s t_b$ in direction $l_b$ to $x$, with parameter $s$ going from zero to one. The other pieces still have zero $l_b$ coordinate. On the moved piece, $t_b\ne0$ and after this shear its new $l_b$ coordinate is $t_b$. Using this coordinate, subtract the linear and quadratic components of $\gamma_b$ in the first two summands by further shears. The resulting piece lies entirely over the punctured $l_b$-axis. These transformations are polynomial automorphisms of $T$. For instance adding $s x_j^2$ to coordinate $x_i$ with $i\ne j$ is accompanied by subtracting $s x_j y_i$ from $y_j$, preserving $x\cdot y$. The same formula applies to a linear combination of output directions different from $j$. Disjointness holds throughout by the unused spare coordinates, including the initial instant by the original disjointness. For an orbit of size two, the opposite $e_b$ gave distinct parabolas before these independent moves became available.

\paragraph{Checking the frames.} For either map the final supporting axis is the same for label $b$. We detail the allowed changes of generators. In the original coordinates $(t_b,\xi_b)$ of Section 3 the frame of $f$ at $Z_b$ is, by (4), a constant invertible change of
\[
                      t_b^M(P_b,\xi_b)
\]
modulo the square. On moving to the new axis, the components of the old $\xi_b$ are an invertible polynomial linear combination, modulo the square of the ideal of that axis, of the new transverse coordinates. To see the precise matrix, use the original first coordinate $t_b$ and coordinates in its kernel. Among the latter let $u$ be the unused $l_b$ coordinate. The shear gives $u'=u+t_b$. After subtracting $\gamma_b(u')$, the new first coordinate is $t_b-u'=-u$ and the remaining nonspare transverse entries differ from the old ones by multiples of $u$, by polynomial differences. Thus the change is a constant change followed by elementary operations. The scalar $t_b^M$ is invertible on the piece. The polynomial $P_b$ is transported as a function on the source. For $g$ only a constant linear change of the transverse coordinates is needed.

Choose a two-plane $M_b$ spanned by $l_b$ and a further unused coordinate vector, avoiding all other axes off zero. By elementary changes the two frames just described can each be put in the form $(a_1,a_2,x_\perp)$ of Section 7 for this plane. Indeed any constant determinant can be absorbed in the first entry, and unit multipliers on transverse entries can be moved to the first using $\operatorname{diag}(u,u^{-1})$. We do not need to reduce an arbitrary matrix over the piece. For instance a common unit factor $v$ on $r$ entries can be concentrated in the first entry by the determinant-one diagonal matrix $\operatorname{diag}(v^{r-1},v^{-1},\ldots,v^{-1})$. Here these operations take place over the coordinate ring of the piece, as allowed by Lemma~\ref{lem:labels}.

The two classes of label $b$ agree in $H^{2r}(T,\Z)$ since $g^*=f^*$ and we made only polynomial homotopies. Their classes on $T_{M_b}$ agree by (8). The other pieces miss $T_{M_b}$ because they avoid zero and their axes meet this plane only at zero. Use Section 7 on the slice to change that one label from the data of $f$ to those of $g$. During this homotopy the moving piece may meet $x=0$, which causes no collision. At its end it again avoids zero. Repeat for all labels in any order. The endpoint lifting in Section 7 and reversal of the changes to $g$ prove Proposition~\ref{prop:chain}.\hfill\qedsymbol

\section{A polynomial homotopy moves the graph}
We need an automorphism on an ambient product. A homotopy alone is insufficient for the final change of variables, so we give the transport argument.

\begin{lemma}[Transport of graphs]\label{lem:orbit}
Let $D=\D_r(P)\times\A^a$, with $r\ge2$. Let $S$ be an irreducible affine variety covered by opens isomorphic to opens of affine space, embedded as a closed subvariety of an affine space $V$. For two morphisms $S\to D$ connected by a chain of polynomial homotopies, a family of automorphisms of $D$ parametrized by $V$ carries the first graph to the second over $S$. Here a family means a regular automorphism over the parameter scheme, with regular inverse.
\end{lemma}

\paragraph{Elementary moves.} The two versions of the shear of Section~8 are
\[
 (z,x_i)\mapsto(z+t y_i,x_i+tP[z,z+t y_i]),\qquad
 (z,y_i)\mapsto(z+t x_i,y_i+tP[z,z+t x_i]).
\]
In each case the other coordinates are fixed. The identities follow by multiplying the divided difference by the change of $z$, and the inverse is given by negating $t$. We may interchange $x,y$, act on them by an invertible matrix and its inverse transpose, and add a skew matrix times $x$ to $y$.

Over a semilocal $\C$-algebra a point can be moved by constant moves until $x_1$ is a unit, even for $r=1$. First make $x_1$ nonzero in every residue field where $x$ is nonzero, by a single complex change of basis. The finitely many proper linear conditions can be avoided over $\C$. At the remaining maximal ideals the shear changing $x_1$ has nonzero linear coefficient since $P(z)=0$ there. A single complex parameter avoids all bad values, including at the first group of ideals.

Over any $\C$-algebra, if $x_1,x_2$ generate the unit ideal we can carry $x$ to the first basis vector. Use a Bezout row followed by $(-x_2,x_1)$ on those two entries and then clear the other entries. A shear fixing $x_1$ changes $z$ to a fixed root, giving $y_1=0$. Skew shifts kill the remaining $y$ and translations kill extra affine coordinates. This gives a fixed constant point $o$. In particular a point over the field $\C$ can be moved to $o$ by constant automorphisms. It follows also that $D$ has the chart property required of $S$, since the open $x_1\ne0$ allows elimination of $y_1$.

\paragraph{Patching.} Over a domain $B$ consider a polynomial path $d(T)$ of points of $D$. Suppose locally on a finite principal cover $s_i\ne0$ it is $\alpha_i(T)d(0)$ with $\alpha_i(0)=1$ an automorphism family over $B[1/s_i,T]$. The increments
\[
             \alpha_i(T+s_i^N U)\alpha_i(T)^{-1}
\]
extend to automorphisms over $B[T,U]$ for large $N$. Before substitution the difference from the identity on any coordinate generator is divisible by the parameter increment with denominators bounded by a power of $s_i$. Clear them for the finitely many generators and for the inverse. The defining equations and inverse identities persist by injectivity of localization on a free $B$-module obtained by tensoring with the complex coordinate ring.

Take $1=\sum b_i s_i^N$ and apply the increments successively with first argument $(\sum_{j<i} b_j s_j^N)T$ and $U=b_iT$. Each carries the previous point on the path to the next by the identity after localization and injectivity. Their composition provides the global family.

\paragraph{Polynomial rings.} Over a polynomial ring over $\C$ in any finite number of variables, each point can be carried to $o$ by an automorphism family. Induct on the number of variables. If $x$ vanishes identically, $z$ is a root and a shear makes $x_1$ nonzero. Otherwise permute the entries to achieve this. If $x_1$ is a unit we are done by the preceding reduction. In the remaining case make the leading coefficient of $x_1$ in the last variable $T$ a nonzero constant by a linear change of polynomial variables, choosing a direction where the top homogeneous part is nonzero.

Localize the ring of the other variables at any maximal ideal to obtain $B_0$. The quotient $B_0[T]/(x_1)$ is finite over $B_0$, hence semilocal. Modulo $x_1$ the remaining $r-1$ pairs satisfy the same equation. Make $x_2$ a unit there by the above constant moves, lifting the moves verbatim using only the remaining pairs and $z$. They preserve $x_1$. Now $x_1,x_2$ generate the unit ideal over $B_0[T]$, so a family $\beta(T)$ takes the point to $o$. It is defined on some principal neighborhood in the base, since all formulas are finite. The family $\beta(T)^{-1}\beta(0)$ takes the initial point to the given point. Use a finite cover, patch as above, apply induction to the initial point, and undo the change of polynomial variables.

\paragraph{Extension in the parameters.} It suffices to treat one path $d(T)$ over $S$. Near any closed point, move $d(0)$ to $o$ by a family $\beta$ independent of $T$, using the unit condition on a neighborhood. Shrink to a principal open of an affine space with chart coordinates $b$ and denominator $q(b)$. The path $\beta d(T)$ is constant $o$ at zero. Replacing $T$ by $q(b)^N T$ for large $N$ extends it to a point over $\C[b,T]$ by clearing denominators of every nonconstant term. By the preceding paragraph there is a polynomial family carrying $o$ to this extended point. Normalize to the identity at zero by right multiplication by the inverse of its value at zero, which fixes $o$. Undo the scaling and conjugate by $\beta$.

This gives the desired families on charts. To extend the parameters, restrict further to a principal open of $S$ inside each chart. Lift the coordinates $b$ there as fractions of polynomials on $V$ and invert also the numerator of $q$ at those fractions. More explicitly, if the chosen open in $S$ is $S_s$, lift $s$ to $\tilde s$ on $V$ and each $b_j$ to $\tilde b_j\in\C[V]_{\tilde s}$. Write $q(\tilde b)=a/\tilde s^m$. Then $V_{\tilde s a}$ maps to the chart and still contains $S_s$. The chart being open in affine space, its coordinates impose no further equations. We have genuine automorphism families over principal opens $p_i\ne0$ in $V$ covering $S$. Apply the increment argument over $\C[V]$, choosing the coefficients of $\sum b_i p_i^N$ to give one on $S$ only, by lifting them from $S$. Each nonempty principal open on $S$ is dense in it, so the path identities hold on $S$. The resulting automorphism is defined over all of $V$. Evaluate at $T=1$ and compose for the chain. This proves Lemma~\ref{lem:orbit}.\hfill\qedsymbol

\paragraph{Consequence for the graph.} Enlarge the source $S_A$ of Section 3 by free affine coordinates and the target $D$ there by free affine coordinates so Proposition~\ref{prop:chain} applies. Extend $f$ by ignoring the additional inputs and using zero for the additional outputs. This is equivariant, with trivial extra representations. Denote the resulting source and target again by $S_A,D$. Each is isomorphic to a standard model with affine factors. Lemma~\ref{lem:orbit} applies in these coordinates and hence also in the original ones. For any affine-space embedding of $S_A$ into $U$, the graph of $f$ in $D\times U$ can be moved to the graph of an isomorphism $S_A\to D$ by an automorphism over $U$. Translating the $U$ variable by the negative of this inverse isomorphism composed with the embedding then takes the graph to $D\times\{0\}$. The straightening need not be equivariant.

\section{Obtaining affine space}
Include the extra affine variables from Section 9 in the ambient spaces below, with no new defining equations.
Write $D=\{h=0\}$ in its ambient representation $P$, with $h:P\to W$ the map $(z,w,Y)\mapsto h_B(z)-Yw$. Let $U$ be the ambient representation of $S_A$. The graph of $f$ in $P\times U$ has equations $q=0$ valued in a representation $Q$. Use the defining equations of $S_A$ and the difference between the $P$-coordinates and an equivariant polynomial lift of $f$ to $U$. Elimination shows these equations generate the graph ideal, and $dq$ is surjective on the graph. The map $h$ pulled from $P$ vanishes on it. Thus
\[
                                 h=\Lambda _0 q
\]
with $\Lambda _0$ a polynomial matrix, chosen equivariant by averaging.

We need a pointwise surjection even away from the graph. Put
\[
 J=\HH(Q\otimes Q,W),\quad P'=P\times U\times J,\quad Q'=Q\oplus J.
\]
Writing $\gamma$ for the extra coordinate of $P'$ put $g=(q,\gamma)$ and define a matrix $\Lambda :Q'\to W$ depending on the base point by
\[
                 \Lambda (a,\delta)=\Lambda _0a+\gamma(q,a)-\delta(q,q).
\]
We have $\Lambda g=h$. Where $q\ne0$ the last term gives surjectivity. Where $q=0$ we have $dh=\Lambda _0\,dq$, which forces $\Lambda _0$ surjective by smoothness and the full differential rank of the equations of $D$.

Take the affine variety with projection $\pi$ to $P'$ defined by
\begin{equation}
 Z=\{(p,L)\in P'\times\HH(W,Q'):\ \Lambda (p)L=1_W,\quad Lh(p)=g(p)\}.
\end{equation}
Every equation is equivariant. At any common fixed point $h(p)=0$ since $W^G=0$, whence $g(p)=0$. Its projection on $S_A$ would be fixed, impossible since $R^G=0$ for the representation used as the $x$-space in Section~3 and $A^G=\varnothing$.

Write $D'=D\times U\times J$ and $E'=\{g=0\}$, the graph at $\gamma=0$.
Every proper subgroup $H<G$ fixes a root of $A$, by the inclusion of $G/H$ in $F$. Taking $x=0$ and $K=0$ gives an $H$-fixed point of $S_A$ and therefore of $E'$. At this point $\Lambda $ is an $H$-equivariant surjection and a linear splitting can be averaged over $H$. Thus $Z^H$ is nonempty.

\paragraph{Adding the auxiliary coordinates.}
The following changes of the data are made \emph{before} forming the final incidence variety. In each case extend the old functions by ignoring the new coordinates except for the explicitly added entries.
\begin{enumerate}
\item Add a free coordinate to $P'$. Both $D'$ and $E'$ acquire an affine factor.
\item Add a coordinate $v$ to $P'$ and the entry $v$ to $g$, with new column zero in $\Lambda$. It is free on $D'$ and zero on $E'$.
\item Add coordinates $\xi$ to $P'$ and the entries $\xi$ to both $h$ and $g$, extending $\Lambda$ by an identity block. Use a representation with no invariant vector for these coordinates, so that the enlarged target of $h$ still has no invariant vector. Pad any number of slots to a multiple of the dimension of a nontrivial irreducible representation, leaving surplus slots unchanged in all auxiliary changes of variables.
\end{enumerate}
The first two operations can use trivial representations. These choices preserve equivariance, surjectivity and $\Lambda g=h$. They keep $E'$ without a common fixed point and with points fixed by each proper subgroup. In particular the argument for absence of fixed points in (9) still works, and the splittings over the latter points can still be averaged.

\begin{proposition}\label{prop:eliminate}
After finitely many additions of the three types above, the variety (9) is isomorphic to affine space.
\end{proposition}
\begin{proof}
Forget equivariance for \emph{the identification only}. The matrix $\Lambda$ splits over the polynomial ring and its kernel is stably free. Add coordinates of type 2 if necessary to trivialize the kernel. In a splitting frame write $g$ as $(h,k)$, with $k$ of length $m=\dim Q'-\dim W$ using current dimensions. A splitting $L$ has unrestricted lower block $M$ in this frame. The equation $Lh=g$ is
\[
                                k=Mh.
\]
The frame persists under the three operations, extending $k$ by the new coordinates in type 2.

Write the ambient coordinates as $(p,u)$, where $u$ has length $m$ and $h=h_0(p)$. Initially $u$ comprises the $U,J$ coordinates, since the graph has codimension $\dim U+\dim J$ inside $D'$. Indeed the enlarged source and target have equal dimension. Add type 2 variables to $u$, and treat types 1 and 3 as part of $p$. By Section 9 some automorphism $\theta$ of $D'$ takes $E'$ onto the locus $u=0$ there. This also holds after the additions by extending $\theta$ by the identity.

On $D'$ write $k\circ\theta^{-1}=B(p,u)u$. Since it generates the ideal of $u=0$ there, $B(p,0)$ is invertible by passage to conormal modules. Postcompose $\theta$ with $(p,u)\mapsto(p,B(p,0)u)$ on $D'$. Then $k\circ\theta^{-1}$ equals $u$ modulo $(u)^2$ there.

Lift this automorphism to the ambient affine space after adding a spare copy of its coordinates of type 3, with padding as needed. The shears in Section 5 using polynomial extensions of $\theta$ and $\theta^{-1}$ carry $(x,0)$ to $(\theta(x),0)$ for $x\in D'$. With the new standard column $h$ including spare coordinates, let $H,K$ be the transported columns for $h,k$ by this ambient change. We have
\[
         (H)=(h),\quad (K,h)=(u,h),\quad K=u\bmod (h,(u)^2).
\]
The transition $H=Ch$ is invertible on the zero scheme of $h$ by the independent differentials. Use the cancelling block $\operatorname{diag}(C,C^{-1})$ of Section 5 with additional coordinates of types 1 and 3 respectively. The previous ambient coordinates are unchanged by this block, so the two conditions on $K$ persist. Now the transition on the enlarged normal equations lifts invertibly. Apply (5) with empty error column and further coordinates of type 3. The transported first column is now an invertible polynomial matrix times the standard $h$, which is still independent of $u$.

Finally use (5) for $K,u$ with error column $h$. Indeed $K-u$ is a sum of terms in $(h)$ and terms quadratic in the entries of $u$, so one can choose a transition matrix reducing to the identity modulo $(u,h)$. The required new variables are of type 2 and are included in the enlarged $u,K$. Thus in the resulting coordinates
\[
                     H=A h,\qquad K=T u+B h
\]
for invertible polynomial matrices $A,T$. The incidence equation $K=M H$ becomes $u=M'h$ by the invertible affine change $M'=T^{-1}(MA-B)$ over the base. Since $h$ is independent of $u$, this eliminates $u$ and leaves polynomial coordinates. Explicitly the inverse from the free variables $(p,M')$ first sets $u=M'h(p)$ and then sets
\[
         M=\bigl(T(p,u)M'+B(p,u)\bigr)A(p,u)^{-1}.
\]
All the entries are polynomial even when the three coefficient matrices depend on $u$. Each addition used here can be made on the original equivariant data, extending previously chosen nonequivariant coordinate changes by identities. The finite sequence of changes thus proves the proposition.
\end{proof}

Conjugating the original regular action by the isomorphism of Proposition~\ref{prop:eliminate} gives an action by polynomial automorphisms of affine space. Its common fixed locus is empty and all proper subgroups have fixed points. Multiplying by the regular representation ensures faithfulness and proves Theorem~\ref{thm:A}.\hfill\qedsymbol

\section{Prescribing the stabilizers}
\begin{proof}[Proof of Theorem~\ref{thm:B}]
Let $\mathcal F$ be as in Theorem~\ref{thm:B} and contain all Dress subgroups. For each subgroup $J$ outside $\mathcal F$, use Theorem~\ref{thm:A} for $J$ to obtain a variety $Z_J$ with no $J$-fixed point and with points fixed by every proper subgroup of $J$. Form
\[
           Y_J=\{f:G\to Z_J\mid f(gj)=j^{-1}f(g)
                                         \text{ for }j\in J\}
\]
with the action of $G$ by left translation on the argument. This is a product of copies of $Z_J$ indexed by $G/J$, with algebraic action.

For any $H\le G$ we have
\[
                  Y_J^H\simeq
                \prod_{g\in H\backslash G/J} Z_J^{\,g^{-1}Hg\cap J}.
\]
Indeed the intersections displayed are the precise consistency conditions for choosing the images of double-coset representatives. If $H\in\mathcal F$ they are all proper in $J$, by closure under conjugation and taking subgroups. If $H\notin\mathcal F$, take $J=H$ and the identity double coset to see an empty factor.

Now take the product of all these $Y_J$ and the regular representation of $G$, using a point for an empty product. Its subgroups with a fixed point are precisely those in $\mathcal F$. In the regular representation the indicator vector of $H$ has stabilizer exactly $H$ for the left translation action. Pairing it with any $H$-fixed point of the other factors therefore realizes $H$ exactly. The product is again affine space.
\end{proof}

\begin{corollary}
If a complex reductive group $L$ has torus identity component $T$, it admits an algebraic action without a common fixed point on some affine space exactly when $L/T$ is not a Dress group.
\end{corollary}
\begin{proof}
For $X=\A^n$ the locus $X^T$ is integrally acyclic by torus Smith theory \cite[p.~1250]{F} and is smooth affine. Apply necessity to the component group acting there. For sufficiency pull back the action of Theorem~\ref{thm:A} and multiply by a faithful representation of $L$.
\end{proof}

\section{Fixed loci with prescribed missing hypersurface}
\begin{proof}[Proof of Theorem~\ref{thm:C}]
The polynomial $p$ may have a singular zero set.

Let $Y$ be affine space with the faithful action of Theorem~\ref{thm:A}. There is an equivariant closed embedding in a representation $V$ without invariant vectors. Indeed let $\rho$ be averaging on $\C[Y]$. Functions in $\ker\rho$ have no common zero, since this kernel contains $f-gf$ for every $f$ and every group element $g$. Choose finitely many $a_i$ in the kernel with $\sum_i a_i b_i=1$. To obtain an identity with both factors in the kernel, average the \emph{whole sum}. The terms involving the invariant parts of $b_i$ average to zero, leaving
\[
            1=|G|^{-1}\sum_{g,i} (g a_i)\,g(b_i-\rho b_i).
\]
Thus there is a finite expression $1=\sum A_j B_j$ with both factors in the kernel. For each algebra generator $f$ of the coordinate ring include $f-\rho f$ and all $(\rho f) A_j$ in a list along with $B_j$. They are in the kernel and generate the algebra. Their finite-dimensional $G$-span has no invariants. Its dual gives the claimed embedding.

Add a further representation without invariants, with dimension at least $\dim Y$, embedding $Y$ at zero in it. In the enlarged $V$ the image is a coordinate subspace after a polynomial change of coordinates. Indeed in spare coordinates record the ordinary affine coordinates of $Y$ by a shear using polynomial lifts from the closed embedding. Then subtract the coordinates of the embedding as polynomials in the recorded coordinates. This leaves just the recorded variables free.

Let $I_Y$ be this graph ideal. Inside $\C[V,t,1/p]$ form the algebra
\[
                            \C[V,t][I_Y/p].
\]
It is polynomial, since after the change above we replace the coordinates cutting out $Y$ by their quotients by $p$. Algebraic independence follows upon inverting $p$. The group acts since it preserves the ideal and fixes $t$. Above $p=0$ every point projects to $Y$ and thus cannot be fixed. Over $p\ne0$ the space is $V\times\{p\ne0\}$, with exactly the stated fixed locus since $V^G=0$. Faithfulness holds on this open since $Y$ was faithful.
\end{proof}

\end{document}